\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}
\newtheoremstyle{tight}{5pt}{5pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\theoremstyle{tight}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\Alt}{\textstyle\bigwedge}
\newcommand{\Ind}{\mathrm{Ind}}
\newcommand{\sg}{\mathrm{sgn}}
\newcommand{\bo}{\boxtimes}
\newcommand{\hook}{(m,1^{N-m})}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2ex plus -.5ex minus -.2ex}{1ex plus .2ex}{\normalfont\large\bfseries}}
\makeatother
\title{\vspace{-1.5em}On Bessenrodt and Bowman's refined Saxl conjecture}
\author{Verity Nwabuisi}
\date{}
\begin{document}
\maketitle
\vspace{-3.5em}
\begin{abstract}
Saxl's conjecture, now a theorem, says that the tensor square of the irreducible representation of the symmetric group indexed by a staircase contains every irreducible representation. Bessenrodt and Bowman conjectured which ones are missing from the symmetric square and from the exterior square. We prove their conjecture, using a submodule of the cyclic module from the proof of Saxl's conjecture that is orthogonal to its image under the exchange of the tensor factors.
\end{abstract}

\section{Introduction}
Let $T_r=r(r+1)/2$, $N=T_m$, $\rho_m=(m,m-1,\dots,1)$, and let $V_m=S^{\rho_m}$ be the Specht module over $\C$. The flip $\tau(v\otimes w)=w\otimes v$ splits $V_m^{\otimes2}=\Sym^2V_m\oplus\Alt^2V_m$ into its eigenspaces for $+1$ and $-1$. Saxl conjectured that $V_m^{\otimes2}$ contains every $S^\lambda$ with $\lambda\vdash N$; OpenAI proved this~\cite{OAI}, and Slonim gave an exposition~\cite{Sl}. Bessenrodt and Bowman conjectured which $S^\lambda$ occur in each square~\cite[Conjecture~10.2]{BB}.

\begin{theorem}\label{main}
Let $m\ge1$ and $\lambda\vdash N$. Then $S^\lambda$ occurs in both $\Sym^2V_m$ and $\Alt^2V_m$, with these exceptions: $S^{(1^N)}$ occurs only in $\Alt^2V_m$ if $m\equiv2\pmod4$, and only in $\Sym^2V_m$ otherwise; $S^{(N)}$, $S^{(N-1,1)}$ and $S^{(N-2,2)}$ occur only in $\Sym^2V_m$; and $S^{(2,2,2)}$ occurs only in $\Sym^2V_3$.
\end{theorem}

Exceptions whose index is not a partition are void. For a $\tau$-stable submodule $W\subseteq V_m^{\otimes2}$ with eigenspaces $W^{\pm}$, we say that $\lambda$ occurs in $W$ \emph{with sign} $\varepsilon\in\{+,-\}$ if $S^\lambda$ occurs in $W^\varepsilon$, and has \emph{both signs} if it occurs with each sign.

In the cyclic submodule $W_m$ of $V_m^{\otimes2}$ from the proof of Saxl's conjecture, a submodule orthogonal to its image under $\tau$ gives both signs to its constituents (Section~\ref{sec:orth}), and two cuts that commute with $\tau$ carry them to almost all shapes (Sections~\ref{sec:cyclic} and~\ref{sec:prop}). Comparing a tensor with its exchange was suggested by Sra's exchange forms~\cite{Sr}.

\section{The cyclic module and its cuts}\label{sec:cyclic}
We use Sagan's conventions for tableaux $t$, tabloids $\{t\}$, polytabloids $e_t$ and column stabilizers $C_t$, so $he_t=\sg(h)e_t$ for $h\in C_t$. Tabloids are orthonormal in $M^\lambda$, and $M^\lambda\otimes M^\lambda$ has the product inner product, for which $\tau$ is unitary. Fill the rows of $\rho_m$ from the bottom row to the top with $1,\dots,N$, increasing from left to right; this is the tableau $p$. Reversing every row gives $q$, and $\{p\}=\{q\}$. The permutation reversing every row of $p$ exchanges $p$ and $q$, so it maps $w_m:=e_p\otimes e_q$ to $\tau w_m$. Hence $W_m:=\C[S_N]w_m$ is $\tau$-stable. Let $X^0$ be the tabloid of shape $\rho_m'=\rho_m$ whose rows are the columns of $p$, and put $a=\sum_{h\in C_p}he_q$. We use two results of OpenAI~\cite{OAI}, in Slonim's form: (S1) every $S^\lambda$ with $\lambda\vdash N$ occurs in $W_m$~\cite[Lemma~1.2]{Sl}; (S2) the rule $\iota(gX^0\otimes1)=\sg(g)\,ge_p\otimes ga$ defines an injective map of $S_N$-modules $\iota\colon M^{\rho_m}\otimes\sg\to W_m$~\cite[Lemma~4.1]{Sl}.

\emph{The cuts.} Let $s\in\{1,2\}$ with $s<m$, and $n=m-s$. The top $s$ rows of $p$ contain the set $I=\{T_n+1,\dots,N\}$, and its bottom $n$ rows form $p_n$; likewise for $q$. Let $p^{\mathrm{top}}$ and $q^{\mathrm{top}}$ be the top $s$ rows, of shape $\beta=(m,\dots,n+1)$, let $Y_{m,s}=\C[S_I](e_{p^{\mathrm{top}}}\otimes e_{q^{\mathrm{top}}})$ and $H=S_{T_n}\times S_I$. Let $\tilde\pi$ be the projection of $M^{\rho_m}\otimes M^{\rho_m}$ that keeps $\{t_1\}\otimes\{t_2\}$ when the top $s$ rows of $t_1$ and $t_2$ have the same set of entries, and kills it otherwise. On the pairs whose common top set is $I$, let $\Theta$ separate top rows from bottom rows: $\Theta(\{t_1\}\otimes\{t_2\})=(\{t_1^{\mathrm{bot}}\}\otimes\{t_2^{\mathrm{bot}}\})\otimes(\{t_1^{\mathrm{top}}\}\otimes\{t_2^{\mathrm{top}}\})$.

\begin{lemma}[{\cite[Lemma~4.2]{Sl}}]\label{cut}
$\tilde\pi(W_m)\cong\Ind_H^{S_N}(W_n\bo Y_{m,s})$, by an isomorphism that takes $\tau$ to $\tau\otimes\tau$.
\end{lemma}

\begin{proof}
A term $h\{p\}\otimes k\{p\}$ of $w_m$, with $h\in C_p$ and $k\in C_q$, survives $\tilde\pi$ only if $hI=kI=I$, since the row and the two column indices of an entry add up to $m+2$. So $\Theta\tilde\pi(w_m)=w_n\otimes(e_{p^{\mathrm{top}}}\otimes e_{q^{\mathrm{top}}})$, and translates by distinct cosets of $H$ have disjoint supports~\cite[\S6]{Sl}. The condition defining $\tilde\pi$ is symmetric in $t_1,t_2$, and $\Theta$ treats the two tensor factors alike.
\end{proof}

Here $Y_{m,1}$, spanned by $e\otimes e$ for the tabloid $e$ of shape $(m)$, is trivial with sign $+$, and $Y_{m,2}=S^{(m,m-1)}\otimes S^{(m,m-1)}$~\cite[Lemma~4.3]{Sl} contains each $\nu\vdash2m-1$ with at most four parts exactly once~\cite[Corollary~4.1]{BWZ}, with sign $+$ if $\nu$ has one odd part and $-$ if it has three~\cite[Theorem~7.11]{BB}.

\emph{Propagation.} If $\eta\vdash T_n$ occurs with sign $\varepsilon$ in $W_n$, $\nu$ with sign $\delta$ in $Y_{m,s}$, and $c^\lambda_{\eta\nu}>0$, then $\lambda$ occurs with sign $\varepsilon\delta$ in $W_m$. Indeed $\Ind_H^{S_N}(S^\eta\bo S^\nu)\ni S^\lambda$ lies in the $\varepsilon\delta$-eigenspace of $\Ind_H^{S_N}(W_n\bo Y_{m,s})$, onto which $\tilde\pi$ maps $W_m^{\varepsilon\delta}$.

For $s=1$, $c^\lambda_{\eta,(m)}>0$ exactly when $\lambda/\eta$ is a horizontal strip. For $s=2$, some $\nu$ with at most four parts has $c^\lambda_{\eta\nu}>0$ exactly when no column of $\lambda/\eta$ has more than four boxes: filling each column from the top with $1,2,\dots$ gives a semistandard filling, and Littlewood--Richardson tableaux increase down columns. So the lower shapes available are the $\eta\vdash T_{m-s}$ with $(\lambda_{s^2+1},\lambda_{s^2+2},\dots)\subseteq\eta\subseteq\lambda$, and such an $\eta$ with both signs in $W_{m-s}$ gives both signs to $\lambda$. A diagram between two nested diagrams grows to any intermediate size by adding corners.

\section{A submodule orthogonal to its flip}\label{sec:orth}
\begin{lemma}\label{stair}
Let $X,Y$ be tabloids of shape $\rho_m$, with rows $X_j,Y_k$ of sizes $m+1-j$, $m+1-k$. If $\langle\iota(X\otimes1),\tau\iota(Y\otimes1)\rangle\neq0$, then $|X_j\cap Y_k|=1$ when $j+k\le m+1$, and $X_j\cap Y_k=\varnothing$ otherwise.
\end{lemma}

\begin{proof}
Write $X=gX^0$ and $Y=g'X^0$. The rows of $X$ are the columns of $gp$, so a transposition $t$ of two letters of $X_j$ negates $ge_p$ and fixes $ga$; likewise for $Y_k$, $g'e_p$ and $g'a$. The pairing is $\pm\langle ge_p,g'a\rangle\langle ga,g'e_p\rangle$. If two letters lie in $X_j\cap Y_k$, their transposition $t$ gives $\langle ge_p,g'a\rangle=\langle tge_p,tg'a\rangle=-\langle ge_p,g'a\rangle=0$. So $(|X_j\cap Y_k|)$ is a $0$-$1$ matrix with row and column sums $m,\dots,1$. Its first row is full, so column $m$ has no other entry, and deleting both leaves the case $m-1$.
\end{proof}

Fix $2\le i\le m/2$. For a tabloid $X$ let $A=X_1\cup\dots\cup X_i$ and $B=X_{m-i+1}\cup\dots\cup X_m$. The tabloids with given $A$, $B$ and middle rows $X_{i+1},\dots,X_{m-i}$ span a module for $S_A\times S_B$ isomorphic to $M^{(m,\dots,m-i+1)}\bo M^{(i,\dots,1)}$. Let the $S_N$-submodule $D_i\subseteq M^{\rho_m}$ be the sum, over all such data, of the parts of these modules of the form $S^\alpha\bo S^\beta$ with $\ell(\alpha)\le i-1$ and $\ell(\beta)=i$.

\begin{lemma}\label{cross}
$\iota(D_i\otimes\sg)$ is orthogonal to $\tau\iota(D_i\otimes\sg)$. Hence, if $S^{\lambda'}$ occurs in $D_i$, then $\lambda$ has both signs in $W_m$.
\end{lemma}

\begin{proof}
The form $F(u,v)=\langle\iota(u\otimes1),\tau\iota(v\otimes1)\rangle$ on $M^{\rho_m}$ is $S_N$-invariant, since the two sign factors cancel. Let $u$ and $v$ lie in the parts of $D_i$ for data $(A,B,\dots)$ and $(A',B',\dots)$. By Lemma~\ref{stair}, $F(u,v)=0$ unless $B\subseteq A'$, since the rows of $B$ meet only the first $i$ rows on the other side. If $B\subseteq A'$, then $S_B$ preserves both parts. It acts on the first through types with exactly $i$ rows, and on the second, by branching from $S_{A'}$, through types with at most $i-1$ rows. So $F(u,v)=0$. For $w\in U:=\iota(D_i\otimes\sg)$ this gives $\|(1\pm\tau)w\|^2=2\|w\|^2$, so $1\pm\tau$ maps $U\cong D_i\otimes\sg$ isomorphically into $W_m^\pm$.
\end{proof}

\emph{A test by $0$-$1$ matrices.} Replace the first $i$ row lengths $m,\dots,m-i+1$ by $i-1$ numbers: start from $m,\dots,m-i+2$ and add the remaining $m-i+1$ units one at a time to a smallest number. Append the middle row lengths $m-i,\dots,i+1$ and the numbers $1,\dots,i-1$. Call the resulting list of $m-2$ numbers $\tilde a$, and put $R(k)=\sum_{v\in\tilde a}\min(v,k)$.

\begin{lemma}\label{flow}
Let $\lambda\vdash N$ with $\lambda_1\ge i$, and suppose that for all $k\ge1$
\begin{equation}\label{inout}
\lambda_1+\dots+\lambda_k\le R(k)+\min(i,k),\qquad\lambda_2+\dots+\lambda_{k+1}\le R(k).
\end{equation}
Then $S^{\lambda'}$ occurs in $D_i$, so $\lambda$ has both signs in $W_m$.
\end{lemma}

\begin{proof}
We seek a $0$-$1$ matrix with column sums $\lambda_1,\lambda_2,\dots$, row sums $a$ (the first $m-i-1$ entries of $\tilde a$) and $i,\dots,1$, and a one in column~$1$ of each of the last $i$ rows; remove these ones and forbid their cells. By the max-flow min-cut theorem the matrix exists if every set of $k$ columns has total demand at most the sum over the rows of $\min(\text{row sum},\text{allowed cells in the set})$. The worst sets are columns $1,\dots,k$ and columns $2,\dots,k+1$, and as $\sum_{r<i}\min(r,k-1)+i=\sum_{r<i}\min(r,k)+\min(i,k)$, the two conditions are~\eqref{inout}.

Let $d_j$ count the ones of column $j$ in the last $i$ rows. If $d_j<d_{j+1}$, move a one left in one of the last $i$ rows and a one right in another row, possible since $\lambda_j\ge\lambda_{j+1}$; column~$1$, where $d_1=i$, is never involved. So we may take $d$ weakly decreasing. Put $\mu=\lambda'$ and $\beta=d'$. Then $\beta\subseteq\mu$ has exactly $i$ rows and $\beta\trianglerighteq(i,\dots,1)$, so $S^\beta$ occurs in $M^{(i,\dots,1)}$ by Young's rule. The other rows place labels with multiplicities $a$ into the columns of $\mu/\beta$, distinct within each column. Write each column increasing and sort each row: in two consecutive rows the overlap is the left end of the upper row and the right end of the lower one, sorting the overlap keeps it strictly increasing downwards, and the other entries only lower the upper ones and raise the lower ones. This semistandard filling puts $s_\mu$ in $s_\beta\prod_{v\in a}h_v$. The constituents $s_\alpha$ of the product of the $i-1$ replacement factors have $\ell(\alpha)\le i-1$ and dominate $(m,\dots,m-i+1)$, so $S^\alpha$ occurs in $M^{(m,\dots,m-i+1)}$, and inducing in stages puts $S^\mu$ in $D_i$.
\end{proof}

\begin{lemma}\label{thin}
Let $m\ge10$, $2\le L=\lambda_1<m$ and $p=\lambda_1+\dots+\lambda_4$. If $p\le2m-2$, or if $p=2m-1$ and $\lambda_5=1$, then $\lambda$ has both signs in $W_m$.
\end{lemma}

\begin{proof}
Take $i=\min(L,\lfloor m/2\rfloor)$ in Lemma~\ref{flow}. As $p<N$, $\lambda$ has at least five rows, $\lambda_1+\lambda_2\le2m-3$ and $\lambda_2\le m-2$. The increasing rearrangement of $\tilde a$ dominates $1,\dots,m-2$ termwise, so $R(k)\ge k(m-2)-\binom k2$ for $k\le5$. This gives~\eqref{inout} for $k=1$, for $k=2$ using also $\lambda_2+\lambda_3\le2p/3\le2m-5$, and for $k=3,4$, where both left sides are at most $2m-1$. For $k\ge5$ both left sides are at most $kh$ with $h=\min(L,(m-1)/2)\le i$, by averaging the first four parts if $p\le2m-2$ and the first five otherwise. Let $M=\max\tilde a=\max\bigl(m,\lceil i(2m-i+1)/(2i-2)\rceil\bigr)$. Then $iM\le N-i$: for $m=\max(10,2i)$ one has $M=19,14,12,10$ for $i=2,3,4,5$ and $M=2i$ for $i\ge6$, and each step $m\mapsto m+1$ raises $iM$ by at most $2i$ and $N$ by $m+1>2i$. Hence $R(M)=N-i\ge Mh$, and $R(5)\ge5m-20\ge5h$, so $R(k)\ge kh$ for $5\le k\le M$ by concavity. For $k>M$ the right sides are $N$ and $N-i\ge N-\lambda_1$.
\end{proof}

\section{Propagation}\label{sec:prop}
\begin{proposition}\label{strong}
Let $m\ge8$. Every $\lambda\vdash N$ with at least three rows, other than $(1^N)$ and $\hook$, has both signs in $W_m$.
\end{proposition}

\begin{proof}
Section~\ref{sec:checks} gives $m=8,9$. Let $m\ge10$, and use induction: among the lower shapes of Section~\ref{sec:cyclic} it suffices to find $\eta$ with at least three rows, $\eta_1\ge2$, and $\eta$ not the hook of width $m-s$. Let $p=\lambda_1+\dots+\lambda_4$.

Let $\lambda=(L,1^{N-L})$ with $L>m$. With at least four rows, the first cut can leave a hook of width $L-m$ or $L-m+1$ with at least three rows, and one of these widths avoids $1$ and $m-1$. With three rows, the second cut leaves $(T_{m-2}-2,1,1)$. Lemma~\ref{thin} covers hooks with $2\le L<m$, so let $\lambda_2\ge2$.

If $p\ge2m+4$, the second cut has five boxes to spare above its lower bound $(\lambda_5,\lambda_6,\dots)$: grow the union of this bound with $(2,2,1)$ inside $\lambda$, which gives a shape that is not a hook.

Let $p\le2m+3$ and $\lambda_1\ge m$. The first cut has lower bound $(\lambda_2,\lambda_3,\dots)$ and $\lambda_1-m$ boxes to spare; a spare box goes to $(2,2)$ first. With none, the bound works unless $\lambda=(m,m-1,1,\dots,1)$, and then the second cut has two boxes to spare above a column, and $(2,2,1,\dots,1)$ works.

Let $\lambda_1<m$. By Lemma~\ref{thin} we may assume $2m-1\le p\le2m+3$. The lower bound $(\lambda_5,\lambda_6,\dots)$ of the second cut has at least three rows, as its size $N-p$ exceeds $2(m-1)$, and $p-2m+1\le4$ boxes to spare. If $\lambda_5=1$, at least one is to spare; put them in the first row as far as $\lambda_1$ allows and the rest anywhere, which gives width between $2$ and $5$. If $\lambda_5\ge2$, a spare box goes to $(2,2)$ first; with none, the width $\lambda_5\le p/4<m-2$ works.
\end{proof}

\section{Two-row shapes}\label{sec:two}
\begin{lemma}\label{product}
Let $\xi,\lambda\vdash a$ and $\zeta,\mu\vdash b$. If $S^\lambda$ occurs in the $\varepsilon$-eigenspace of $\tau$ on $(S^\xi)^{\otimes2}$, and $S^\mu$ in the $\delta$-eigenspace on $(S^\zeta)^{\otimes2}$, then $S^{\lambda+\mu}$ occurs in the $\varepsilon\delta$-eigenspace on $(S^{\xi+\zeta})^{\otimes2}$. This remains true with $\xi$ or $\zeta$ replaced by its conjugate.
\end{lemma}

\begin{proof}
Let $R=\Sym(E\otimes E\otimes F)$ for complex vector spaces $E,F$ of large dimension, and $\sigma$ the ring automorphism exchanging the two copies of $E$. By Schur--Weyl duality the multiplicity space of $S_\xi E\otimes S_\xi E\otimes S_\lambda F$ in $R$ is $(S^\xi\otimes S^\xi\otimes S^\lambda)^{S_a}\cong\mathrm{Hom}_{S_a}(S^\lambda,S^\xi\otimes S^\xi)$, with $\sigma$ acting by the flip. So $R$ has highest weight vectors $u$ of weight $(\xi,\xi,\lambda)$ and $v$ of weight $(\zeta,\zeta,\mu)$ with $\sigma u=\varepsilon u$ and $\sigma v=\delta v$. As $R$ is a domain, $uv\ne0$ is a highest weight vector of weight $(\xi+\zeta,\xi+\zeta,\lambda+\mu)$ with $\sigma(uv)=\varepsilon\delta\,uv$. Finally $(S^{\xi'})^{\otimes2}=(S^\xi\otimes\sg)^{\otimes2}\cong(S^\xi)^{\otimes2}$, compatibly with $\tau$.
\end{proof}

The tensor squares of $(4,3,2,1)$ and $(5,4,3,2)$ contain every two-row shape, and that of $(2,2,2,2)$ contains $(8-j,j)$ for $j=0,2,4$ (Section~\ref{sec:checks}). So by Lemma~\ref{product} the square of $B=(m,m-1,m-2,m-3)$, one of the first two plus copies of $(2,2,2,2)$, contains every $(|B|-j,j)$. As $\rho_m=\rho_{m-4}+B'$ and $|B|$ is even, Lemma~\ref{product} and induction from $4\le m\le7$ give both signs to $(N-j,j)$ for $3\le j\le N/2$.

For $j\le2$ the restriction of $V_m$ to $S_{N-j}\times S_j$ is multiplicity-free by Pieri's rule, with real irreducibles, so its invariants in $V_m^{\otimes2}$ are symmetric. By Young's rule $\Alt^2V_m$ has no constituent $(N-i,i)$ with $i\le j$, and by (S1) these occur in $\Sym^2V_m$.

\section{The hook}\label{sec:hook}
Let $d=m-1$ and $U$ the standard representation, so that $\hook$ is $\sg\otimes\Alt^dU$. Give each $\pi\in S_N$ the probability $\chi(\pi)^2/N!$, where $\chi=\chi^{\rho_m}$. The staircase is a $2$-core, so $\chi$ vanishes on permutations with an even cycle, and the support consists of even permutations. Let $X$ be the number of fixed points of $\pi$, $m_j$ its number of $j$-cycles, $P_\pi(z)=\prod_{j\text{ odd}}(1+z^j)^{m_j}=\det(1+z\pi)$ and $A_j=\E[z^j]P_\pi$. Then $A_j=\dim\mathrm{Hom}(\Alt^j\C^N,V_m^{\otimes2})$, which is unchanged by twisting $\Alt^j\C^N$ by $\sg$, and $\hook$ occurs $g=\E[z^d]\bigl(P_\pi(z)/(1+z)\bigr)$ times. If $\Delta$ is the trace of $\tau$ on its multiplicity space, it occurs $(g\pm\Delta)/2$ times in the two squares. Since $[z^d]P_\pi\ge\binom Xd$, and fixing an ordered list of $d$ labels gives the norm of the restriction to $S_{N-d}$, we get the mass bound $A_d\ge\E\binom Xd=\frac1{d!}\sum_{\alpha\vdash N-d}(f^{\rho_m/\alpha})^2\ge\binom md\,d!=m!$, because removing any $d$ of the $m$ corners of $\rho_m$ leaves $d$ separate boxes.

Let $c_j$ count the self-conjugate $\alpha\subseteq\rho_m$ of size $N-j$, and $p(j)$ the partitions of $j$. We claim the trace bound $|\Delta|\le\sum_{j=0}^d\sqrt{c_j\,p(j)\,A_j}$. Indeed $\Alt^j\C^N\otimes\sg=\Ind(\sg_{N-j}\bo1_j)$. Let $b_{\alpha\beta}$ be the multiplicity of $S^\alpha\bo S^\beta$ in the restriction of $V_m$ to $S_{N-j}\times S_j$. Its character vanishes when the first component is odd, as the permutation then has an even cycle, so $b_{\alpha'\beta}=b_{\alpha\beta}$. By Frobenius reciprocity the multiplicity space of $\Alt^j\C^N\otimes\sg$ is the sum over $(\alpha,\beta)$ of $\C^{b_{\alpha\beta}}\otimes\C^{b_{\alpha'\beta}}$, of dimension $\sum b_{\alpha\beta}^2=A_j$. The flip exchanges the summands for $\alpha$ and $\alpha'$, and for $\alpha=\alpha'$ has trace $\pm b_{\alpha\beta}$; Cauchy--Schwarz bounds its trace by $\sqrt{c_jp(j)A_j}$. Since $\Alt^j\C^N=\Alt^jU\oplus\Alt^{j-1}U$, the triangle inequality gives the trace bound.

Now fix an integer $f\in(d,2d]$ and $t\in(0,1)$. There are at most $N/3$ cycles of length at least $3$, so evaluation at $t$ bounds the coefficients of $P_\pi$ up to degree $d$ on $\{X<f\}$ by $U_f=t^{-d}(1+t)^{f-1}(1+t^3)^{N/3}$. The degree-$d$ coefficient of $P_\pi/(1+z)$ is at least $-U_0=-t^{-d}(1+t^3)^{N/3}$ on $\{X=0\}$, nonnegative on $\{X\ge1\}$, and at least $(1-d/f)[z^d]P_\pi$ on $\{X\ge f\}$, since $\binom{X-1}r\ge(1-d/f)\binom Xr$ for $r\le d$. On $\{X\ge f\}$ the ratios $\binom X{j-h}/\binom X{d-h}$ decrease in $X$ and in $h$. Hence, with $R_j=\max\bigl(1,\binom fj/\binom fd\bigr)$,
\begin{equation}\label{gA}
g\ge(1-d/f)(A_d-U_f)-U_0,\qquad A_j\le U_f+R_jA_d\quad(0\le j\le d).
\end{equation}

\begin{lemma}\label{hooklemma}
For $m\ge10$, $\hook$ has both signs in $V_m^{\otimes2}$.
\end{lemma}

\begin{proof}
Let $m\ge16$, $f=2d$ and $t=(d/N)^{1/3}\le1/2$. Then $R_j=1$, and $U_0\le U_f\le\bigl((9/4)^3e\,N/d\bigr)^{d/3}\le(18m)^{d/3}\le m!/10$. The last inequality holds at $m=16$, and the ratio of consecutive left sides is at most $(18em)^{1/3}<m+1$. A self-conjugate shape is determined by its diagonal arms, so $c_j,p(j)\le2^m$. By the mass and trace bounds and~\eqref{gA}, $g\ge0.35A_d$ and $|\Delta|/A_d\le m2^m\sqrt{1.1/m!}<0.25$, the last bound decreasing from $m=16$. So $(g\pm\Delta)/2>0$. For $10\le m\le15$ take $t=1/2$, $f=14,17,20,23,26,28$, and round $N/3$ up. Dividing~\eqref{gA} by $A_d\ge M:=m!$ and applying Cauchy--Schwarz to the trace bound, it suffices that $a:=(1-d/f)(M-U_f)-U_0>0$ and $a^2>m\sum_{j=0}^dc_j\,p(j)\,(U_f+R_jM)$, which Section~\ref{sec:checks} verifies.
\end{proof}

\section{Small cases and the proof of Theorem~\ref{main}}\label{sec:checks}
For $\lambda,\theta\vdash n$, the multiplicity $g$ of $S^\lambda$ in $(S^\theta)^{\otimes2}$ and the trace $\Delta$ of $\tau$ on its multiplicity space are given by $(g,\Delta)=\sum_{\pi\vdash n}z_\pi^{-1}\chi^\lambda(\pi)\bigl(\chi^\theta(\pi)^2,\chi^\theta(\pi^2)\bigr)$, where $\pi^2$ is the type of the square of a permutation of type $\pi$. Evaluated by the Murnaghan--Nakayama rule, these sums prove Theorem~\ref{main} for $m\le7$, give the two-row squares of Section~\ref{sec:two}, and give $(g,\Delta)=(84465,65)$ and $(1057858,1868)$ for the hook at $m=8,9$. Applied to all partitions of $T_1,\dots,T_9$ in turn, from the known signs of $(1^N)$, $(N)$, $(N-1,1)$ and $(N-2,2)$, propagation and Lemma~\ref{flow} give both signs at $m=8,9$ to every shape with at least three rows except $(1^N)$ and the hook; a lower shape of unknown sign suffices when $\nu$ of both signs occur, by (S1). The program \texttt{CheckRefinedSaxl.py} makes these computations, the comparisons of Lemma~\ref{hooklemma}, and a check of the signs in $Y_{m,2}$ for $m\le7$, in exact arithmetic.

For $m\ge8$, Proposition~\ref{strong}, the hook values at $m=8,9$, Lemma~\ref{hooklemma} and Section~\ref{sec:two} now cover every shape except $(1^N)$, and $S^{(1^N)}$ occurs once in $V_m^{\otimes2}$, with sign $(-1)^{(N-\lceil m/2\rceil)/2}$~\cite[Theorem~6.1]{BB}, which is negative exactly when $m\equiv2\pmod4$. This proves Theorem~\ref{main}.

\section*{AI statement}
The author made no mathematical contribution to the results in this paper; they were obtained incidentally using GPT-6.3 Astra at high reasoning effort. The author has taken time to read and understand the proofs to some extent.


\begin{thebibliography}{BWZ}\footnotesize\raggedright\setlength{\itemsep}{0pt}
\bibitem[BB]{BB} C.~Bessenrodt and C.~Bowman, \emph{Splitting Kronecker squares, $2$-decomposition numbers, Catalan combinatorics, and the Saxl conjecture}, Algebr.\ Comb.\ \textbf{6} (2023), 863--899.
\bibitem[BWZ]{BWZ} A.~A.~H.~Brown, S.~van Willigenburg and M.~Zabrocki, \emph{Expressions for Catalan Kronecker products}, Pacific J.\ Math.\ \textbf{248} (2010), 31--48.
\bibitem[OAI]{OAI} OpenAI, \emph{A cyclic polytabloid proof of Saxl's conjecture}, preprint, 2026.
\bibitem[Sl]{Sl} Z.~Slonim, \emph{The Saxl conjecture}, preprint, 2026, \href{https://arxiv.org/abs/2612.02906}{arXiv:2612.02906}.
\bibitem[Sr]{Sr} S.~Sra, \emph{Lieb's permanental dominance conjecture for ordinary immanants}, preprint, 2026, \href{https://hexagonmath.org/2612.01823}{Hexagon 2612.01823}.
\end{thebibliography}
\end{document}